\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[width=158mm,height=242mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr,xurl}
\definecolor{ink}{HTML}{174E60}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Inverse scans and periodic collisions in left-permutive elementary cellular automata},
 pdfauthor={Eirik Strøm}]{hyperref}
\newtheoremstyle{plaincompact}{8pt}{6pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{plaincompact}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\LL}{\mathcal L}
\newcommand{\SSS}{\mathcal S}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\sub}[1]{\par\medskip\noindent{\bfseries #1.}\enspace}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Inverse scans and periodic collisions in\\[4pt]
left-permutive elementary cellular automata\par}
\vspace{9pt}
{\large Eirik Str{\o}m}\par
\smallskip
{\small Project direction and methodology\enspace $\cdot$\enspace AI use detailed in Section~\ref{sec:formal}}
\end{center}
\begin{abstract}
How many consecutive output bits, starting at $y_{j+1}$ and extending to the right, are needed to determine the unknown input pair $(x_j,x_{j+1})$? For all sixteen left-permutive elementary rules we compute the distribution of the length needed for the four possible boundary states to merge, given independent fair output bits. The families represented by Rules~45 and~30 have mean lengths six and ten, respectively. For the eight nonlinear rules on labelled rings we evaluate ordered collision spectra, preimage histograms and the conditional entropy of a uniform input given its output. The scan tail shares its exponential rate with the normalized ordered pair count, the missing fraction and the entropy loss. The rate is $1/\sqrt 2$ for the Rule~45 family and $\lambda/2$ for the Rule~30 family, where $\lambda^3=\lambda^2+2$ and $\lambda>0$. In the first family the ring limits use even widths, since all three ring quantities vanish at odd widths.
\end{abstract}
\section{Two ways to measure ambiguity}
A six-cell binary ring has 64 labelled configurations. The first five columns of counts below group the outputs of one update by their number of predecessors. Rule~45 misses eight outputs and Rule~30 misses twelve. The last two columns measure ambiguity in two different ways.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
&\multicolumn{5}{c}{Predecessors per output}&\multicolumn{2}{c}{Counts at length six}\\
\cmidrule(lr){2-6}\cmidrule(l){7-8}
Rule & 0 & 1 & 2 & 3 & 4 & Unresolved words & Ordered collisions\\\midrule
45 & 8 & 49 & 6 & 1 & 0 & 22 & 18\\
30 & 12 & 41 & 10 & 1 & 0 & 42 & 26\\\bottomrule
\end{tabular}
\end{center}
Cut the ring open. Given the output at a site and the input bits at that site and its right neighbour, we can recover the input bit on the left. Starting from the four possible boundary pairs, scan the output from right to left. Two scans that meet stay together. An output word is \emph{unresolved} if at least two scans end in distinct states.

The same pair graph answers both questions. On an interval, count a word once if it labels a path along which two states stay distinct. On a ring, count every such path that returns each state to its own starting point. Thus the six double targets and one triple target of Rule~45 contribute $6\cdot2+1\cdot6=18$ ordered collisions.

Survival can persist for odd lengths. Under Rule~45 the single symbol $1$ sends the ordered pair of states $(1,2)$ to $(2,1)$ in the numbering of Section~\ref{sec:rules}. The set returns, but the two states exchange places. No ordered pair of distinct states returns in an odd number of steps for this family. Theorems~\ref{t:scan}--\ref{t:rates} explain why the open and periodic counts nevertheless share a growth rate on even lengths. All lengths here are spatial. We take just one synchronous step.
\par\medskip\noindent{\small\textbf{Keywords}\enspace Cellular automata, synchronizing words, preimage enumeration, collision spectra, conditional entropy.}

\newpage
\section{Rules, boundary states and prior work}\label{sec:rules}
Write $\oplus$ for addition in $\F_2$. Left permutivity means that the two values of $f(l,c,r)$ obtained by varying $l$ are different for each $(c,r)$. Thus
\[
 f(l,c,r)=l\oplus g(c,r),\qquad
 G=\sum_{c,r\in\{0,1\}}2^{2c+r}g(c,r),\qquad R=G+16(15-G).
\]
Here $R$ is the elementary rule number, with bit $4l+2c+r$ equal to $f(l,c,r)$. The sixteen choices of $G$ fall into four families.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule Family & Rule numbers & Description of $g$\\\midrule
$\SSS$ & $15,240$ & constant\\
$\A$ & $45,75,180,210$ & nonlinear, represented by $G=13$\\
$\B$ & $30,120,135,225$ & nonlinear, represented by $G=14$\\
$\LL$ & $60,90,105,150,165,195$ & nonconstant affine\\\bottomrule
\end{tabular}
\end{center}
On $\Z$ or $\Z/n\Z$ put $y_j=F(x)_j=f(x_{j-1},x_j,x_{j+1})$. On rings write $F_n$ for this map and $X_n=\{0,1\}^{\Z/n\Z}$ for its domain and codomain. We use every $n\ge1$, with modular indexing even when neighbours coincide. Encode $(c,r)$ by $i=2c+r$ in $D=\{0,1,2,3\}$. Given $y_j=b$, the pair $(x_j,x_{j+1})$ advances to $(x_{j-1},x_j)$ by
\begin{equation}\label{eq:T}
 T_b(i)=2\bigl(b\oplus g(c,r)\bigr)+c .
\end{equation}
Complementing the output exchanges the labels $0,1$. Conjugating by bit complement replaces $g(c,r)$ by $g(1-c,1-r)$ and relabels states by $i\mapsto3-i$ and outputs by $b\mapsto1-b$. Applying these operations to each nonlinear representative gives exactly its row above. They preserve word counts, tuple spectra and the multiset of fiber sizes by relabelling. Only one-step statistics are used.

\sub{What is known}The results of Nobe and Yura \cite[pp.~5794--5798, Theorem~2 and Table~1]{ny} give the width-by-width reversibility classification here. Their test on the two uniform inputs excludes all of $\B$ and Rules~60, 90, 165 and 195 at every width. Their table gives all widths for $\SSS$, odd widths for $\A$, and widths coprime to three for 105 and 150. Their sixteen rules reversible infinitely often and our sixteen left-permutive rules have eight members in common. See also Bhattacharjee and Das \cite[Example~2 and Table~3]{bd}. Hudcov\'a's finer description for Rule~45 \cite[Section~3.3]{hud} entails the entire $\A$ histogram below.

All eight nonlinear rules have Boolean degree two. Haislip \cite{hai} proves periodic collision existence more broadly, for binary quadratic rules on a window of length $k$, with period dividing $P^2$ for the least power of two $P\ge k$. McIntosh \cite{mc91} developed a matrix method for preimage moments and frequencies. Our focus is the distribution of scan lengths, the full $\B$ histogram at every width and the rates linking the two experiments.

\sub{What the earlier counts imply}Once the $\A$ histogram is known, it gives every factorial moment sum and the entropy loss. By Theorem~\ref{t:spec}, those sums give the power traces of each collision matrix. For a matrix of dimension $m$, Newton's identities recover the characteristic polynomial from the first $m$ traces. Thus the $\A$ spectra are implicit in the known counts together with the trace identity and dimensions. We compute them directly to exhibit the mechanism behind the parity restriction.

\newpage
\section{The inverse scan}\label{sec:scan}
Read a word $w=b_1\cdots b_k$ in that order and put $T_w=T_{b_k}\circ\cdots\circ T_{b_1}$, with the empty word acting identically. Fix $j\in\Z$. For the pair $(x_j,x_{j+1})$ we use the word $w_k=y_{j+k}\cdots y_{j+1}$. Start with all four pairs at the far end. Each gives a unique input block by \eqref{eq:T}. The pairs consistent with this window alone are exactly $T_{w_k}(D)$.

For Rule~30, Jen \cite[Section~4, Case~a, pp.~434--435]{jen} counts open preimages by their leading pair. The total is four, but the number of nonzero entries tells us whether all four choices agree. For Rule~45, Hudcov\'a \cite[Section~3.3, Fig.~3.2, p.~39]{hud} marks transitions to constant maps in a Cayley graph. With the reading order aligned, avoiding those exits describes the unresolved words. We count them by length.
\[
 K=\min\{k\ge0:|T_{w_k}(D)|=1\},\qquad
 a_k=\#\{w\in\{0,1\}^k:|T_w(D)|>1\}.
\]
The empty minimum is infinity. The test requires both bits to agree. A single bit can be determined sooner. The output bits for this experiment are independent and fair.
The dashes below mark cases outside the nonlinear rate comparison. Their window lengths are given pointwise.
\begin{thm}[Pair coalescence]\label{t:scan}
For every $k\ge0$, $\Pr(K>k)=a_k/2^k$. With $A_R(z)=\sum_{k\ge0}a_kz^k$, the laws are
\begin{center}
\begin{tabular}{@{}clcc@{}}
\toprule Family & $A_R(z)$ & $\E K$ & $\lim_{k\to\infty}\Pr(K>k)^{1/k}$\\\midrule
$\SSS$ & $1+2z$ & $2$ & ---\\[5pt]
$\A$ & $\dfrac{1+z}{(1-z)(1-2z^2)}$ & $6$ & $1/\sqrt 2$\\[8pt]
$\B$ & $\dfrac{1+z^2}{(1-z)(1-z-2z^3)}$ & $10$ & $\lambda/2$\\[5pt]
$\LL$ & $1/(1-2z)$ & $\infty$ & ---\\\bottomrule
\end{tabular}
\end{center}
Here $\lambda$ is the unique positive root of $t^3-t^2-2$. In $\SSS$ and $\LL$, respectively, $K=2$ and $K=\infty$ for every output.
\end{thm}
\begin{proof}
Extending the window prepends a letter to the scan. Since $T_b(D)\subseteq D$, the final sets are nested. Hence $K>k$ exactly when $w_k$ is counted by $a_k$, giving the probability and $\E K=\sum_{k\ge0}a_k/2^k$ by summing tails.

A constant $g$ determines one bit per step until both are known. For $g=d\oplus ac\oplus br$ in $\LL$, the homogeneous equation $\delta_{i-1}=a\delta_i\oplus b\delta_{i+1}$ has a solution with no adjacent zeros. Use all ones when $a+b=1$ as integers, and repeat $110$ when $a=b=1$. Adding this solution to any open predecessor block changes the final pair without changing the output.

For a nonsingleton subset $P$ let $U_P$ count by length the words leaving $P$ nonsingleton. Once two states agree, no continuation separates them. The subset construction \cite{graphs} therefore gives the unique coefficientwise solution
\begin{equation}\label{eq:sub}
 U_P=1+z\sum_{b:\,|T_b(P)|>1}U_{T_b(P)},\qquad A_R=U_D .
\end{equation}

\newpage
The tables list all reachable nonsingletons for the representatives. A string such as $023$ denotes a set of states and a dash denotes a singleton image. For instance, starting from $D$, the word $000$ leaves Rule~45 at a singleton via $023,23$, while Rule~30 reaches $03$ via $023,03$.
\begin{center}
\begin{tabular}[t]{@{}ccc@{}}
\toprule Rule 45 & $T_0$ & $T_1$\\\midrule
$0123$ & $023$ & $012$\\
$023$ & $23$ & $01$\\
$012$ & $023$ & $012$\\
$23$ & --- & ---\\
$01$ & $02$ & $02$\\
$02$ & $23$ & $01$\\\bottomrule
\end{tabular}\qquad\qquad
\begin{tabular}[t]{@{}ccc@{}}
\toprule Rule 30 & $T_0$ & $T_1$\\\midrule
$0123$ & $023$ & $012$\\
$023$ & $03$ & $12$\\
$012$ & $023$ & $012$\\
$03$ & $03$ & $12$\\
$12$ & $23$ & $01$\\
$23$ & --- & ---\\
$01$ & $02$ & $02$\\
$02$ & $03$ & $12$\\\bottomrule
\end{tabular}
\end{center}
For either table, rows with identical successors have identical series. Write $U=U_D=U_{012}$, $V=U_{023}=U_{02}$ and $J=U_{01}$. Then
\[
 U=1+z(V+U),\qquad U_{23}=1,\qquad J=1+2zV .
\]
For Rule~45, $V=1+z(1+J)$, giving $V=(1+2z)/(1-2z^2)$. For Rule~30, $U_{03}=V$, $U_{12}=1+z(1+J)$ and $V=1+z(V+U_{12})$, giving $V=(1+z+2z^2)/(1-z-2z^3)$. Substituting in $U=(1+zV)/(1-z)$ gives the two asserted series.

For $\A$, extraction of coefficients gives $a_{2m}=3\cdot2^m-2$ and $a_{2m+1}=4\cdot2^m-2$. Both subsequences give the same root limit. For $\B$, multiplication by $1-z-2z^3$ gives
\[
 a_{k+3}=a_{k+2}+2a_k+2\quad(k\ge0),\qquad (a_0,a_1,a_2)=(1,2,4).
\]
Thus $b_k=a_k+1$ obeys $b_{k+3}=b_{k+2}+2b_k$. The function $t^2(t-1)$ is nonpositive on $[0,1]$ and strictly increasing from zero to four on $[1,2]$, and continues increasing. Hence $1<\lambda<2$. Since $\lambda^k$ satisfies the same recurrence as $b_k$, the minimum and maximum of $b_i/\lambda^i$ for $i=0,1,2$ bound $b_k/\lambda^k$ for every $k$ by induction. Both bounds are positive, so $a_k^{1/k}\to\lambda$.

It follows that both series converge at $z=1/2$. Evaluation gives six and ten. The two pointwise cases give the remaining means.
\end{proof}

\sub{Why orientation matters}Equation~\eqref{eq:sub} removes the first letter of an arbitrary word. In the probability experiment, a longer window adds a new first letter. Counting all words of a given length makes these descriptions compatible. Nesting at a fixed site uses the second description.

\newpage
\section{Ordered collisions on a ring}\label{sec:spec}
For $y\in X_n$ define $d_y=|F_n^{-1}(y)|$, $N_j(n)=\#\{y:d_y=j\}$ and
\[
 C_k(n)=\sum_{y\in X_n}(d_y)_k,\qquad
 (d)_k=d(d-1)\cdots(d-k+1).
\]
These are unnormalized factorial moment sums. Each term counts ordered lists of distinct inputs with output $y$. Thus $C_2(n)/2^n$ is the mean number of other inputs sharing the output of a uniform input.

For a fixed output word, McIntosh \cite[Section~10.2, pp.~36--37]{mcdb} takes the trace of the matrix product for cyclic boundaries in (26) and sums all entries for unrestricted boundaries in (27). His tensor calculation of the second moment on p.~37 uses (27). For our rules every word has four open preimages. The scan asks whether all four share a leading pair.\par McIntosh \cite[Second moment, Higher moments and Partitioned pair matrix]{mc91} develops tensor powers for ordinary moments and separates equal from unequal pairs. His later account \cite[Ancestors (4)--(6)]{mc93} describes ordered product diagrams. Ordinary powers allow repetition. A triple fiber contributes nine pairs, three equal and six distinct. Since $\sum_y d_y=2^n$,
\[
 \sum_y d_y^2=2^n+C_2(n).
\]
Nobe and Yura \cite[pp.~5792--5793, Theorem~1]{ny} encode periodic outputs by a noncommuting word trace. The coefficient of each word is its preimage count. Using a common label in each coordinate \cite{graphs}, we restrict directly to distinct tuples.

Let $\Omega_k$ consist of ordered $k$-tuples of distinct elements of $D$. Define
\[
 Q_k(\alpha,\beta)=\#\{b\in\{0,1\}:T_b(\alpha_i)=\beta_i\text{ for all }i\},
 \qquad \alpha,\beta\in\Omega_k .
\]
A letter that merges two entries contributes no edge. Each admissible label counts separately.

\begin{thm}[Ordered collision spectra]\label{t:spec}
For $R\in\A\cup\B$, $n\ge1$ and $k=2,3,4$,
\[
 C_k(n)=\tr(Q_k^n).
\]
The dimensions are $12,24,24$, respectively. With $\chi_k(t)=\det(tI-Q_k)$ the polynomials are
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule Family & $\chi_2(t)$ & $\chi_3(t)$ & $\chi_4(t)$\\\midrule
$\A$ & $t^8(t^2-1)(t^2-2)$ & $t^{18}(t^2-1)^3$ & $t^{24}$\\
$\B$ & $t^8(t-1)(t^3-t^2-2)$ & $t^{18}(t^3-1)^2$ & $t^{24}$\\\bottomrule
\end{tabular}
\end{center}
\end{thm}
\begin{proof}
Fix the starting site. Two predecessors of $y$ agreeing on a boundary pair agree after each backward step by \eqref{eq:T}. After one circuit they agree everywhere. Thus distinct predecessors give distinct states throughout, and each ordered tuple yields a closed labelled walk of length $n$ in $\Omega_k$.

Conversely, read each coordinate around a closed walk. Consecutive pairs overlap in one bit, including the last and first pairs. They therefore specify a unique ring input, with local equations \eqref{eq:T} and common output given by the labels. For $n=1$ closure forces both bits equal. For $n=2$ the two pairs reverse one another. This bijection proves the trace formula, with no division by the length or by a rotation orbit size. The dimensions are $(4)_k$.
\newpage
\sub{Pairs}The entries below are ordered successors of ascending pairs. Reversing the initial order reverses the successor. A dash now means the two entries merge.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
&\multicolumn{2}{c}{Rule 45}&\multicolumn{2}{c}{Rule 30}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
Pair & $0$ & $1$ & $0$ & $1$\\\midrule
$01$ & $20$ & $02$ & $02$ & $20$\\
$02$ & $23$ & $01$ & $03$ & $21$\\
$03$ & $23$ & $01$ & $03$ & $21$\\
$12$ & $03$ & $21$ & $23$ & $01$\\
$13$ & $03$ & $21$ & $23$ & $01$\\
$23$ & --- & --- & --- & ---\\\bottomrule
\end{tabular}
\end{center}
Vertices outside directed cycles give a factor $t$ each, by ordering the strongly connected components. On the remaining vertices, pair reversal commutes with adjacency. Split functions over $\mathbb R$ into their symmetric and antisymmetric parts and use ascending pairs as coordinates. An edge to a descending pair acquires a minus sign in the second part.

For Rule~45, only the pairs over $01,02,12$ can lie on cycles. Indeed $13$ has no incoming edge, $23$ has no outgoing edge and $03$ cannot return. On those three coordinates the two blocks are
\[
 M_+=\begin{pmatrix}0&2&0\\1&0&0\\0&0&1\end{pmatrix},\qquad
 M_-=\begin{pmatrix}0&0&0\\1&0&0\\0&0&-1\end{pmatrix}.
\]
They give $(t^2-2)(t-1)$ and $t^2(t+1)$. Six transient vertices supply $t^6$.

For Rule~30, discard $13,23$ and their reversals. In order $01,02,03,12$ the blocks are
\[
 M_+=\begin{pmatrix}0&2&0&0\\0&0&1&1\\0&0&1&1\\1&0&0&0\end{pmatrix},\qquad
 M_-=\begin{pmatrix}0&0&0&0\\0&0&1&-1\\0&0&1&-1\\1&0&0&0\end{pmatrix}.
\]
Expanding $tI-M_\pm$ along the first row gives $t^3(t-1)-2t$ and $t^3(t-1)$, respectively. Multiplying by the transient factor $t^4$ gives the stated $\chi_2$.

\sub{Triples and quadruples}McIntosh \cite[Reversible Automata]{mc93} describes the single-label cycles of Rules~30 and~45 and loops off the diagonal of the pair graph. In particular, the label $1$ has a fixed state and a two-cycle for Rule~45 and a three-cycle for Rule~30. For both representatives the images of $D$ are $023$ and $012$. Hence $Q_4=0$. A surviving triple must land on one of these two sets. Either next letter shrinks $023$, and only label $1$ keeps $012$ there. On $012$ it acts by a transposition for Rule~45 and a three-cycle for Rule~30. The six orderings thus form three two-cycles or two three-cycles, with the other eighteen vertices transient. Each cycle of length $s$ gives $t^s-1$. The relabellings of Section~\ref{sec:rules} transfer all factors to the other six rules.
\end{proof}

\newpage
\section{Recovering the preimage counts}\label{sec:hist}
The preimage count of an output is its indegree in the state-transition graph. Liou and Chen \cite{lc} study such distributions by direct counting. McIntosh \cite[Moments and frequencies]{mc91} recovers frequencies from ordinary moments by Vandermonde inversion. Here the factorial basis makes the inversion triangular. Only two nontrivial factorial moment sums are needed.

\begin{thm}[Preimage histograms]\label{t:hist}
Let $n\ge1$ and $R\in\A\cup\B$. Put $q=2^{n/2}$ for even $n$, $e=\mathbf 1_{\{3\mid n\}}$ and
\[
 S_0=3,\quad S_1=S_2=1,\quad S_n=S_{n-1}+2S_{n-3}\quad(n\ge3),
 \qquad u=\frac{1+S_n}{2}.
\]
The following tables give the factorial counts and the complete histogram. All $N_j$ for $j>4$ are zero.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule Family and width & $C_2$ & $C_3$ & $C_4$\\\midrule
$\A$, odd & $0$ & $0$ & $0$\\
$\A$, even & $2+2q$ & $6$ & $0$\\
$\B$, all & $1+S_n$ & $6e$ & $0$\\\bottomrule
\end{tabular}
\qquad
\begin{tabular}{@{}lccccc@{}}
\toprule & $N_0$ & $N_1$ & $N_2$ & $N_3$ & $N_4$\\\midrule
$\A$, odd & $0$ & $2^n$ & $0$ & $0$ & $0$\\
$\A$, even & $q$ & $(q-1)^2$ & $q-2$ & $1$ & $0$\\
$\B$, all & $u-e$ & $2^n-2u+3e$ & $u-3e$ & $e$ & $0$\\\bottomrule
\end{tabular}
\end{center}
\end{thm}
\begin{proof}
Triangularizing over $\mathbb C$ gives the trace of each positive power as the corresponding power sum, including algebraic multiplicity. In $\A$ the second factorial moment sum $C_2$ is
\[
 1+(-1)^n+(\sqrt2)^n+(-\sqrt2)^n,
\]
and $C_3$ is $3(1+(-1)^n)$. In $\B$ $C_2$ is $1+S_n$, since the three roots of $t^3-t^2-2$ have power sums $3,1,1$ at orders $0,1,2$ by Vi\`ete's formulas, and each satisfies the indicated recurrence for its powers. The sum $C_3$ comes from two copies of the cube roots of unity. Their powers sum to $6e$.

The fourth factorial moment sum $C_4$ vanishes. Since $(d)_4>0$ for $d\ge4$, only sizes zero through three contribute. Counting targets and then inputs gives $\sum_j N_j=\sum_j jN_j=2^n$. Thus
\[
 N_3=C_3/6,\qquad N_2=C_2/2-3N_3,\qquad
 N_0=N_2+2N_3,\qquad N_1=2^n-N_0-N_2-N_3.
\]
Substitution gives the second table. In particular $u$ is an integer since $C_2$ counts both orders of every pair.
\end{proof}
\sub{Earlier counts}Hudcov\'a \cite[Section~3.3, Corollaries~24, 26--27 and the paragraph before Theorem~28]{hud} counts fixed points and identifies the exceptional Rule~45 words. At even width, a nonempty even subset of either parity class specifies the zero positions of a double target, giving $2(2^{n/2-1}-1)=q-2$ choices. Theorem~28 there gives odd-width reversibility. For $n\ge3$, Haugland and Omland's Proposition~5.1 \cite{ho} at $d=2$ (Rule~180) also gives the missing count for $\A$. Counting excess preimages in their proof yields the remaining entries for those widths.\par Wuensche and Lesser \cite[pp.~30--32, Fig.~3.7]{wl} give the periodic three-preimage bound for Rule~30 and examples of equality. Powley and Stepney \cite[Table~4]{ps} count preimages of homogeneous cyclic targets.

\newpage
\section{Information lost in one update}\label{sec:loss}
Choose $X$ uniformly from $X_n$ and set $Y=F_n(X)$. The output $y$ now has probability $d_y/2^n$. Missing outputs have zero probability, whereas an output with three predecessors is sampled three times as often as one with a unique predecessor. This weighting matters for entropy.

\begin{thm}[Common spatial rates]\label{t:rates}
For each nonlinear family and every $n\ge1$, the conditional entropy in bits is
\begin{equation}\label{eq:loss}
 H_n=H(X\mid Y)=\frac{2N_2(n)+3\log_2(3)N_3(n)}{2^n}.
\end{equation}
For each of the three sequences
\[
 D_n\in\left\{\frac{C_2(n)}{2^n},\ \frac{N_0(n)}{2^n},\ H_n\right\}
\]
taken in turn, the root limits are
\[
 \lim_{\substack{n\to\infty\\ n\in I}} D_n^{1/n}
 =\lim_{k\to\infty}\Pr(K>k)^{1/k}
 =\begin{cases}
 1/\sqrt2 & R\in\A,\quad I=\{2,4,6,\ldots\},\\
 \lambda/2 & R\in\B,\quad I=\{1,2,3,\ldots\}.
 \end{cases}
\]
For $\A$ all three ring quantities are zero at every odd width.
\end{thm}
\begin{proof}
Conditionally on $Y=y$ of positive probability, $X$ is uniform on its $d_y$ predecessors. Averaging $\log_2 d_y$ over these outputs gives \eqref{eq:loss}. The histogram equations imply
\[
 2N_0\le C_2\le 3N_0,\qquad
 \frac{\log_2 3}{2} C_2\le 2^nH_n\le C_2.
\]
Indeed the coefficients of $N_2,N_3$ in $C_2$ are $2,6$, respectively. Constant factors disappear on taking roots, so it suffices to consider $C_2/2^n$.

For $\A$ on even widths, $q=(\sqrt2)^n$ and $C_2=2+2q$. For $\B$ the sequence $S_n$ satisfies the same positive recurrence as $a_n+1$ in the scan proof. The first three values of $S_i/\lambda^i$ again give strictly positive lower and upper bounds valid at all indices. Hence $(1+S_n)^{1/n}\to\lambda$. Dividing by $2^n$ gives the stated rates, and Theorem~\ref{t:hist} gives the odd-width assertion.
\end{proof}

\sub{Interpretation}At length six, $a_6$ counts distinct words admitting a surviving pair, whereas $C_2(6)$ counts ordered closed paths with multiplicity. What links these different counts is that the same quadratic or cubic factor appears in the scan recurrence and in the pair spectrum. In $\A$ the two dominant eigenvalues of opposite sign cancel on odd circuits. They do not cancel in the scan count. In $\B$ the missing count grows while its fraction tends to zero. Domain and Gutowitz \cite[Fig.~6]{dg} fitted an exponential decline to Rule~30 samples, and Artificial Wasteland \cite{aw} reports finite counts through width 64. The formula $N_0=u-e$ gives the count at every positive width.\par For Haugland and Omland's A2 (Rule~120), Theorem~\ref{t:hist} and direct enumeration give an image fraction of $923/1024$ at $n=10$, while their Section~7 table \cite{ho} lists $0.87$.

\newpage
\section{Affine rules for comparison}\label{sec:aff}
The constant and nonconstant affine rows of Section~\ref{sec:rules} complete the ring census. The following elementary calculation also illustrates why a scan that never merges need not give a collision at every width.

\begin{prop}[Affine background]\label{t:aff}
Let $g(c,r)=d\oplus ac\oplus br$ and $n\ge1$. Put
\[
 h=\deg\gcd(1+az+bz^2,z^n-1)\quad\text{over }\F_2.
\]
Then $N_{2^h}=2^{n-h}$, $N_0=2^n-2^{n-h}$, all other entries vanish and $H_n=h$ bits. The values of $h$ are
\begin{center}
\begin{tabular}{@{}ccl@{}}
\toprule $(a,b)$ & Rules & $h$\\\midrule
$(0,0)$ & $15,240$ & $0$\\
$(1,0)$ & $60,195$ & $1$\\
$(0,1)$ & $90,165$ & $1$ for odd $n$, $2$ for even $n$\\
$(1,1)$ & $105,150$ & $2$ if $3\mid n$, otherwise $0$\\\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
The constant translates the output. Represent $x$ by $\sum_j x_j z^{-j}$ modulo $z^n-1$. Up to the unit $z^{-1}$ the linear part multiplies by $P=1+az+bz^2$. Write $P=DP'$ and $z^n-1=DQ$ with $D$ the monic gcd. Then $Px=0$ in the quotient exactly when $Q$ divides $x$, by coprimality. The kernel consists of $Q$ times the polynomials of degree below $h$, including zero. Nonempty fibers are cosets, giving the counts and entropy.

The first two rows follow from $P=1$ or $1+z$. For $P=(1+z)^2$, the root $1$ of $z^n-1$ is simple for odd $n$ by differentiation, and has multiplicity at least two for even $n$ by squaring. The two roots of $1+z+z^2$ in $\F_4$ have order three, giving the last row. See also \cite[p.~31]{wl} for Rule~150.
\end{proof}

\section{Proof checks and reproducibility}\label{sec:formal}
Lean~4.24.0 checked formal statements of Theorems~\ref{t:scan}--\ref{t:rates} and Proposition~\ref{t:aff} locally with Mathlib at commit \texttt{f897ebcf72cd16f89ab4577d0c826cd14afaafc7}. The scan uses a fair product measure on integer sites. Rings use functions on $\Z/n\Z$ with $n$ nonzero. The entropy definition sums the conditional information of each input under the uniform distribution.

The formal proofs sometimes use different calculations. For example, the trace sequences can be checked by matrix recurrences without choosing complex roots. The correspondence concerns the mathematical statements. The prose, historical comparisons and bibliography are outside the formal checks.

\newpage
\sub{Scope of the checks}A separate AI evaluation compared the statements with the intended claims, reviewed assumptions and replayed the proofs in a clean build on the same installed kernel and cached dependencies. The reported axioms were confined to propositional extensionality, classical choice and quotient soundness. This gives no independent kernel certification. Direct enumeration of the sixteen maps through width twelve, word counts through length 21 and exact matrix computations provide additional finite checks. The all-width statements and limits rely on the proofs.

\sub{Supplement}The accompanying \href{https://github.com/Kvitorm/inverse-scans/releases/tag/v1.0.0}{source files} map the numbered results to Lean declarations and include the finite checks. The 18 proof modules and the final import check compiled in a clean project using Lean~4.24.0 and the pinned, precompiled dependencies.

\sub{Contributions and AI use}Eirik Str{\o}m directed the project, designed the research workflow and coordinated the work. OpenAI's ChatGPT and Codex systems developed the mathematical arguments, surveyed prior work, wrote the code and Lean proofs, ran the computational checks and drafted the manuscript. The models used included GPT-6.2 and GPT-6.3.

\end{document}